\pdftrailerid{}
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.0in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Subquadratic windows for one-sided detection under a global pole count},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\e}{\mathrm e}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\begin{document}
\begin{center}
{\Large\bfseries Subquadratic windows for one-sided detection\\ under a global pole count\par}
\medskip Robert Barritz\par
Prepared with substantive AI assistance\par
{\small Preprint $\cdot$ Version 2 $\cdot$ 28 November 2026}
\end{center}

\noindent\textbf{Abstract.}
For a real, absolutely summable exponential expansion with an
$O(\e^{\theta u})$ remainder, a global pole count $N(T)\ll T\log T$ suffices
for exponentially large weighted positive mass on every sufficiently late
window of length $C_{g,\theta}(\log U)^2/(\log\log U)$ starting at $U$,
provided some exponent has real part above $\theta$ and all real-pole
coefficients are positive. Ordinates may cluster and the real parts may
differ. A compactly supported positive density cancels entire groups of
unwanted modes. The proof moves zeros of a sinc transform to prescribed
complex nodes, bounds the interpolation error on contours around groups of
nodes, and subtracts its inverse transform inside a region of constant
positive density.

\para{Assurance status} The window bound and its finite filter lemma are provisional.
Two AI reviewers reconstructed the earlier, wider window bound. Two AI reviewers examined successive drafts of the sharper bound.
Exact calculations check two finite filter configurations. The uniform
estimates rest on the written argument. No formal verification or
qualified human mathematical reading is documented.

\section{The window bound}
Write $g_+(u)=\max(g(u),0)$ and
\[
 J_\theta(g;U,H)=\int_U^{U+H}\e^{-\theta u}g_+(u)\,du.
\]
Let $\mathcal S$ be a set of distinct complex exponents, finite in every bounded
height range, with $0\le\Re\rho\le B<2$ and $B=\sup_{\mathcal S}\Re\rho$.
Assume that $\mathcal S$ and its nonzero coefficients $a_\rho$ respect
complex conjugation, and that $a_\rho>0$ at real exponents. For $u\ge0$
let $g$ be real and locally integrable, with
\begin{equation}\label{expansion}
 g(u)=\sum_{\rho\in\mathcal S}a_\rho\e^{\rho u}+O(\e^{\theta u}),
 \qquad \sum_\rho |a_\rho|<\infty,\qquad \theta<B .
\end{equation}
We assume the remainder bound in \eqref{expansion} in the time variable
for all sufficiently large $u$. As a consequence, the Laplace transform has
the indicated poles to the right of $\theta$: integrate termwise to the
right of $B$ and continue the partial-fraction series, which converges
normally on compact sets away from the poles. The proof below works
directly with \eqref{expansion}. We retain the bounded strip of exponents
in the statement throughout.

\begin{theorem}\label{main}
Suppose \eqref{expansion} holds and
\[
 N(T)=\#\{\rho\in\mathcal S:0\le\Im\rho\le T\}\ll(1+T)\log(2+T).
\]
Fix the expansion and the threshold $\theta$. There are constants
$C_{g,\theta},d_{g,\theta}>0$ and an onset $U_0$, all allowed to depend
on these data, such that for every $U\ge U_0$,
\[
 J_\theta\!\left(g;U,C_{g,\theta}\frac{(\log U)^2}{\log\log U}\right)
 \ge \e^{d_{g,\theta} U}.
\]
\end{theorem}

\para{When the top real part is attained} In this case a fixed window length
suffices. To see this, let $f(u)=\sum_{\Re\rho=B}a_\rho e^{i(\Im\rho)u}$,
$S=\sum_{\Re\rho=B}|a_\rho|$ and $Q=\sum_{\Re\rho=B}|a_\rho|^2>0$.
Absolute summability and dominated convergence give
$e^{-Bu}g(u)=f(u)+o(1)$, even if lower real parts approach $B$.
Write $\langle h\rangle$ for the mean on $[U,U+H]$. As $H\to\infty$,
$\langle f\rangle$ tends to the nonnegative constant coefficient (zero if absent)
and $\langle |f|^2\rangle\to Q$, uniformly in $U$. Indeed each nonconstant
mode of frequency $\nu$ has mean of modulus at most $2/(H|\nu|)$,
and both Fourier series are absolutely summable, so one can truncate first.
Since $f$ is real and bounded by $S$, $2f_+=|f|+f\ge |f|^2/S+f$.
Fix $H$ large enough that $\langle f_+\rangle\ge Q/(4S)$ for all $U$.
The $o(1)$ error then gives $J_\theta(g;U,H)\gg H e^{(B-\theta)U}$
for all large $U$. The growing-window estimate addresses the case in which
the supremum is approached only by exponents of smaller real part.

To see the cost of treating modes individually, normalize at real part
$\beta_*$. For an unwanted exponent with tilt $s=\Re\rho-\beta_*$ and
ordinate $\gamma>0$, masses proportional to $1$ and $\e^{-s\pi/\gamma}$
at $0$ and $\pi/\gamma$ cancel the mode. Convolution adds the support lengths.
Summing $1/\gamma$ through $T$ costs up to $O((\log T)^2)$ by the global
count. A unit interval near $2^j$ may contain order $j2^j$ ordinates.
In a bin of relative width $1/q$, each cosine factor has size $O(1/q)$
near its center. Thus $O(1+n/\log q)$ factors pay for exponential growth
in the occupancy $n$. Summing their support costs over the octaves gives
the saving. Version 1 obtained a denominator $\sqrt{\log\log U}$ \cite{vone}.
The improvement comes from keeping the leading constant in the support estimate.
The correction fits inside the positive plateau whenever its distance to the
edge is positive; Section 3 reserves a margin of at least $L/4$. The proof gives no numerical onset for Theorem~\ref{main}.

Kozma and Oravecz bound zero-free intervals for finite integer spectra by a
sum of reciprocal frequencies and give an exact formula for one consecutive
band \cite[Theorems 1 and 2]{ko}. Steinerberger's bound for trigonometric polynomials counts distinct
frequency norms \cite[Theorem 1]{problem}.
Here the zeros to be imposed may be off the real
axis, and one further mode must survive to give a lower bound for positive
mass. The earlier Dirichlet application uses summability of reciprocal
ordinates in the upper spectrum \cite{averaging}. Theorem~\ref{main} uses a
global counting bound instead. Its conclusion concerns the expansions
\eqref{expansion}; an arithmetic application would also have to supply
that expansion and its remainder. For the broader meromorphic transform class, a smooth one-pole example
can vanish throughout arbitrarily late prescribed windows of this length
\cite[Theorem~1]{landau}. Here \eqref{expansion} imposes a time-domain
remainder: a sole real exponent $\beta>\theta$ with positive coefficient
gives $g(u)=a_\beta e^{\beta u}+O(e^{\theta u})>0$ eventually.
The optimal window order in the unattained case is open here.

Sections 2--4 construct the finite filter. The two estimates on which the
argument turns are \eqref{three}, controlling a rational function on the
boundary of a union of rectangles, and the comparison of \eqref{plateau} with the support and norm
bound in Section 4, which ensures positivity after correction. Section 5 selects a
surviving pole and treats the infinite tail.

\section{A finite filter and its grid}
Use the Fourier transform $F(z)=\int \e^{izt}\,d\mu(t)$. The exponent
$s+i\gamma$ corresponds to $z=\gamma-is$, whose reflected partner is
$-\bar z$. For a large cutoff $T$ put
\begin{equation}\label{parameters}
 J=\lceil\log_2(2+T)\rceil,\quad X_0=2^{\lceil10\log_2 J\rceil},
 \quad q=\lceil J^{1/4}\rceil,\quad L=\Lambda J^2/\log_2 J .
\end{equation}
We use $\log$ for the natural logarithm and $\log_2$ for base two. The fixed prefactor $\Lambda=\Lambda(C,K)$ in the lemma below will be chosen
after the attenuation strength $M$. For every fixed $\Lambda>0$ one eventually
has $1\le L\le J^4$ and $Jq/L\to0$. These comparisons allow the product
estimates to be made with constants independent of $\Lambda$.
An octave of scale $X$ means $[X,2X)$ with $X$ a power of two.

\begin{lemma}\label{finite}
Fix $C,K>0$. Let a finite node set be invariant under $a\mapsto-\bar a$,
with $|\Im a|\le K$ and $X_0\le|\Re a|\le T$. Suppose that in each
positive octave of scale $X$ there are at most $CJX$ nodes. For all
sufficiently large $J$, a positive probability on an interval of length
$O_{C,K}(L)$ has transform zero at every node. The bound and threshold
are uniform in the positions and number of nodes subject to these conditions.
\end{lemma}

For the proof, assume the set is nonempty and merge duplicate nodes. Use
all positive octaves from $X_0$ through the one containing $T$, with last
scale $X_1$. Divide each into $q$ equal half-open bins and reflect them to
the negative axis. Write $X_I$ for the unsigned scale of bin $I$ and
$n_I$ for its occupancy. For each positive target $a$ assign a different
point $b_a$ of $(\pi/L)\mathbb Z$ in its bin. The nearest unused grid
point satisfies
\[
 |a-b_a|\le D_I:=K+4\pi(n_I+1)/L.
\]
Indeed half the bin is longer than $2\pi(n_I+1)/L$ for large $J$, since
$Jq/L\to0$. In the longer direction from $\Re a$ there are more grid
points within that distance than have already been used. Reflect the assignments.
With $S_v(z)=\sin(vz)/(vz)$ and $S_v(0)=1$, put
\begin{equation}\label{rational}
 R(z)=\prod_a\frac{1-z/a}{1-z/b_a},\qquad G(z)=S_L(z)R(z).
\end{equation}
Each assigned denominator consumes one simple sinc zero. Thus $G$ is
entire and has every target zero, including a target on the grid: at that
point at most one denominator is removed, and the numerator supplies the
target multiplicity.

For each occupied bin draw a rectangle extending $r_I=4(D_I+K+1)$ past
both ends and to heights $\pm r_I$. Let $\Omega$ be the interior of their
union, with its boundary positively oriented. A boundary point is outside
the interior of every rectangle. Its distance from every target in bin $I$
is at least $r_I-K$. It lies on the side of some rectangle, say that of bin
$I_0$, so $|\Im w|\le r_{I_0}$ and the horizontal distance to $I_0$ is at
most $r_{I_0}$. Uniformly, $r_I=o(X_I/q)$. There are $O(qJ)$ rectangles,
and their total perimeter is $\exp(O_{C,K}(J))$ by \eqref{parameters}.
Every nonempty vertical slice of the closed union is a centered interval.
Each component therefore has a polygonal exterior boundary with no holes.
The contour follows $\partial\Omega$ once: interior edges are discarded and coincident exposed segments are counted once. Its vertical
segments are subsegments of the original vertical sides.

\section{Uniform bounds around groups of zeros}
For $X_0/4\le |x|\le4X_1$ choose an available octave scale $X$ nearest
to $|x|$ on a logarithmic scale. Thus $1/4\le |x|/X\le4$. Define
\[
 E_X=J^4+J^2qX/L,\qquad
 n(x)=\sum_{\operatorname{dist}(x,I)\le X_I/(2q)}n_I .
\]
Call the bins in this sum near $x$. A bin whose rectangle contributes
a boundary point $w$ is near $\Re w$ for large $J$.

\para{Product estimates} Uniformly in this range, for a constant depending
only on $C,K$,
\begin{align}
 \log^+|G(x)|&\ll n(x)+E_X,\nonumber\\
 \log^+|1/R(w)|&\ll n(x)+E_X \quad(w\in\partial\Omega,\ x=\Re w).
 \label{cost}
\end{align}
Here $\log^+y=\max(0,\log y)$, extended by zero at $y=0$.
On the contour each near-bin factor of $1/R$ has modulus at most
$2(1+D_I/(r_I-K))$. On the real axis it is the distinct \emph{grid
denominators} that control the estimate for $G$. Discard the nearest
one temporarily. Numbering the others by distance gives distances at
least $k\pi/(2L)$ for the $k$th remaining point: an interval of length
less than $k\pi/L$ cannot contain $k+1$ grid points. The logarithm of the
remaining near product is bounded, apart from $O(n(x))$ for normalization,
by the logarithm of
\[
 \prod_{k=1}^{n(x)} (1+C'(n(x)+1+KL)/k).
\]
Rounding the numerator parameter up to an integer bounds this product by
a binomial coefficient, with logarithm $O_K(n(x)+L+1)$. For the nearest
denominator, $|S_L(x)|\le\min(1,L|x-b_a|)$ by the centered uniform
transform formula and its derivative bound. This costs at most
$\log(1+LD_I)$. With no near nodes use $|S_L(x)|\le1$ directly.

For completeness, split the other octaves of scale $Y$ into three ranges.
\begin{itemize}
\item If $Y<|x|/8$, both the normalization and the distance ratio for each
node cost $O(D_I/Y)$ in logarithm for either direction of the ratio.
Summing $O_C(JY)$ nodes per octave gives $O_{C,K}(J^2+J^2 X/L)$.
\item For $|x|/8\le Y\le 8|z|$, use $z=x$ or $z=w$. On the contour
$|\Im w|=o(|x|/q)$, so these are a bounded number of comparable octaves.
For non-near bins both distances to $z$ are $\gg X/q$, as seen in real
projection. Using $\log(1+v)\le v$, the cost is $O(D_Iq/X)$ per node
including normalization, hence $O_{C,K}(Jq+J^2qX/L)$ in total.
\item For $Y>8|z|$, expand $\log R$ at zero, \emph{pairing} $a,-\bar a$
and $b_a,-b_a$. The grid linear coefficient cancels. The target one has
modulus $|1/a-1/\bar a|\le2K/Y^2$ and is imaginary. In degree $k\ge2$,
both $|a|$ and $|b_a|$ are at least $Y$. Factoring the difference
of powers gives
\[
 |a^{-k}-b_a^{-k}|
 \le |a^{-1}-b_a^{-1}|
 \sum_{j=0}^{k-1}|a|^{-j}|b_a|^{-(k-1-j)}
 \le kD_I/Y^{k+1}.
\]
The total for a pair beyond the linear term is $O(D_I|z|^2/Y^3)$.
Geometric summation with $D_I\ll_{C,K}1+JY/L$ gives
$O_{C,K}(J+J^2 X/L)$, including the linear term. On the contour the linear term need not vanish: its modulus summed
over these octaves is $O_{C,K}(J|z|\sum_{Y>8|z|}Y^{-1})=O_{C,K}(J)$.
The bounds apply to
both signs of $\Re\log R$.
\end{itemize}
This proves \eqref{cost}. Two end ranges will be needed on the real axis.
For $|x|<X_0/4$ the same series converges in every octave, and its linear
term has zero real part. Thus
\begin{equation}\label{smallx}
 \log^+|G(x)|\ll_{C,K}
       (J/X_0^2+J^2/(LX_0))x^2 .
\end{equation}
For $|x|>4X_1$ all absolute node ordinates are at most $2X_1$. Their distances
from $x$ are at least $|x|/2$, so summation of $O(D_I/Y)$ per node gives
$\log^+|G(x)|\ll_{C,K} E_{X_1}$.

\para{Attenuation and its support cost}
Take a fixed parameter $M$ to be chosen below. Define the even transform
\begin{equation}\label{atten}
 A(z)=S_1(z)^4\prod_X S_{16/X}(z)^{\lceil M E_X\rceil}
       \prod_{I}\cos\!\left(\frac{\pi z}{2c_I}\right)^{\lceil M n_I/\log q\rceil},
\end{equation}
with the last product over occupied positive bins of centers $c_I$.
Every factor is the transform of a positive probability. Adding support
half-widths gives a half-width $d$ bounded by
\begin{equation}\label{type}
 d\le 4+\frac{32(MJ^4+1)}{X_0}+\frac{16MJ^3q}{L}
+\frac{\pi MCJ^2}{2\log q}+\frac{\pi q}{X_0}.
\end{equation}
There are at most $J$ octaves and $\sum_X X^{-1}\le 2/X_0$.
Sum $16(1+ME_X)/X$ over them for the sinc cost. For the cosines,
$c_I\ge X$ and $\sum_{I\subset[X,2X)}n_I\le CJX$; rounding up adds
at most $\pi q/(2X)$ per octave. This covers the case in which a single
bin holds every node of its octave.
Let $\bar d(J)$ denote the right side of \eqref{type}, common to all admissible lists. After division by $L$, the mixed sinc term is
$O_{M,\Lambda}(J^{-3/4}(\log J)^2)$, while $\log q=(\log J)/4+o(1)$ gives
\[
 \lim_{J\to\infty}\bar d(J)/L= 2\pi MC/(\Lambda\log 2).
\]
Every list has $d\le\bar d(J)$. For any fixed $M$, choosing
$\Lambda=128(1+MC)$ makes the right side smaller than $1/8$, so
$d\le L/4$ eventually. To choose $M$ without circular dependence, we
first derive the required attenuation under the condition $d<L$.

The three bounds used for interpolation are
\begin{align}
 |A(x)G(x)|&\ll(1+|x|)^{-4} &&(x\in\R),\nonumber\\
 |A(w)\cos(Lw)/R(w)|&\le\e^{-J^3} &&(w\in\partial\Omega),\label{three}\\
 |A(x)^2S_{2L}(x)|&\le\e^{-J^3} &&(x\in\Omega\cap\R).\nonumber
\end{align}
To see the local saving, near $I$ or its reflection one has
$|z\mp c_I|=O(X_I/q)$, including the imaginary height on the contour.
The elementary sine bound $|\sin v|\le|v|\e^{|\Im v|}$ bounds the cosine
in \eqref{atten} by $C'/q$. Its full power contributes at most
$\exp(-M n_I/2)$ for large $J$. At a given $x$ the near bins have the same
sign, so a positive bin's factor is used only once. For the octave $X$
chosen above,
\[
 |S_{16/X}(z)|\le \e^{16|\Im z|/X}/(16|z|/X),
 \qquad 16|z|/X\ge4 .
\]
This gives $\exp(-(\log 4)M E_X)$ after allowing for exponential type.
All type costs from $A$ together are at most $\exp(d|\Im z|)$.
For real $|x|>4X_1$ use the last octave. For $|x|<X_0/4$, the first
octave gives $|S_{16/X_0}(x)|\le\exp(-c(x/X_0)^2)$ by Taylor expansion
at zero and compactness away from zero. Its power dominates
\eqref{smallx}. Keep $|S_1(x)|^4$ for real-line decay.

The contour estimate is the critical uniformity check.
Write $x=\Re w$, and let $I_0$ contribute the side through $w$.
The reciprocal product costs at most $c_1(n(x)+E_X)$ in logarithm by
\eqref{cost}. Whenever $d<L$, the total type cost satisfies
\[
 (L+d)|\Im w|\le 2Lr_{I_0}
 \le c_2(L+n_{I_0}+1)\le 3c_2(E_X+n(x)).
\]
Here $c_1$ depends only on $C,K$ and $c_2$ only on $K$. After extracting
type, the near cosines cost at most $-Mn(x)/2$ in logarithm and the
chosen octave sinc at most $-M(\log 4)E_X$. Thus
\[
 \log|A(w)\cos(Lw)/R(w)|
 \le (c_1+3c_2-M/2)n(x)+(c_1+3c_2-M\log4)E_X .
\]
Fix $M$ large enough to leave at least $E_X$ of decay and to dominate
the fixed constants in the real-axis estimates, including \eqref{smallx}.
Then set $\Lambda=128(1+MC)$ and take $J$ large enough for $d\le L/4$ by \eqref{type} and for the
stated near-bin contraction. Since $E_X\ge J^4$, the contour bound
follows. On the real line there is no type cost and the retained $S_1^4$
gives the integrable decay in \eqref{three}.
For the third bound in \eqref{three}, real points of $\Omega$ are
at comparable high octaves and the octave contraction alone suffices.

\section{Recovering a positive density}
Start with $F_0=A^2 S_{2L}$. In time this convolves a probability on
$[-2d,2d]$ with the uniform density on $[-2L,2L]$. Hence
\begin{equation}\label{plateau}
 f_0(t)=1/(4L)\qquad (|t|<2L-2d).
\end{equation}
We will subtract a real correction supported strictly inside this
interval with sup norm below $1/(8L)$.

Let $h(z)=A(z)\cos(Lz)/R(z)$, and let $P$ be the sum of its principal
parts at all finite poles, with no polynomial part. These poles lie at the
targets. Put $E=AGP$. The zeros of $G$ remove all the poles in $E$, and
$S_{2L}=S_L\cos(Lz)$ gives
\begin{equation}\label{correct}
 F_0-E=AG(h-P).
\end{equation}
The right-hand side vanishes at the targets because $h-P$ is entire.
Individual interpolation residues can be large. We estimate their sum
before taking absolute values of its contribution on the real axis.

For real $x$ off the contour and away from poles,
\[
 P(x)=\frac1{2\pi i}\int_{\partial\Omega}\frac{h(w)}{x-w}\,dw
         +\mathbf 1_\Omega(x)h(x).
\]
The pole at $w=x$, when inside, has residue $-h(x)$, accounting for the
plus sign on the right. After multiplication by $AG$ the interior term
is $F_0$. For $\Im w\ne0$,
\[
 \int_\R\frac{(1+|x|)^{-4}}{|x-w|}\,dx
 \ll 1+\log^+(1/|\Im w|).
\]
Split at unit horizontal distance from $\Re w$ and integrate
$(v^2+|\Im w|^2)^{-1/2}$ on the inner piece. The logarithm is integrable
along a vertical side crossing the real axis, and every horizontal side
has height at least one in modulus. The sum over sides is bounded by
a constant times their total length plus their number. By \eqref{three},
including its estimate for $F_0$ on the real interior of length $O(T)$,
\begin{equation}\label{Lone}
 \|E\|_{L^1(\R)}\le\exp(-J^3+O_{C,K}(J)).
\end{equation}

Under our transform convention the inverse has sup norm at most
$\|E\|_1/(2\pi)$. Its support is in $[-L-d,L+d]$. To verify the latter
claim, for each fixed list and all sufficiently large $|z|$, the rational
functions satisfy $R(z)=O(1)$ and $P(z)=O(1/|z|)$. Retaining $S_L$ and
$S_1^4$ gives $|E(z)|\ll_{\rm list}(1+|z|)^{-6}\e^{(L+d)|\Im z|}$
there. Shift the contour of the inverse integral downward for $t>L+d$
and upward for $t<-L-d$. Entirety permits the shift and the exponential
decays on the displaced line. Only this support argument uses
list-dependent constants. The symmetry under $z\mapsto-\bar z$, including
that of the sum of principal parts, makes the inverse real.
Since $L-3d\ge L/4$, its support lies inside \eqref{plateau}, where
\eqref{Lone} makes its absolute value less than $1/(8L)$ for large $J$.
On the correction's support the difference is at least $1/(8L)$.
Elsewhere it equals $f_0$. Its integral is positive since it is positive
throughout the interior of the plateau.
After normalization its support has length at most $4L+4d$. This proves
Lemma~\ref{finite}.

\section{Selecting one pole on a forward window}
Fix $\theta<\sigma<B$. Among exponents above $\sigma$, select a real
one if available; otherwise select a conjugate pair of least positive
ordinate. Such a minimum exists by local finiteness. Write the selected
exponent as $\rho_*=\beta_*+i\omega$, $\omega\ge0$. Normalize $g$ by
$\e^{-\beta_*u}$. Call a nonreal pair unwanted if its real part exceeds $\sigma$ and
it is distinct from the selected pair. Retain all real exponents.
For $T=U$ and any unwanted upper ordinate with
$2X_0+2\omega\le\gamma\le T$, impose three Fourier zeros:
\[
 a=\gamma-i(\Re\rho-\beta_*),\qquad a-\omega,\qquad a+\omega .
\]
Use their reflections and the parameters of \eqref{parameters} for cutoff
$T+\omega$. For these nodes one may take $K=B-\sigma$.
A positive octave $[X,2X)$ receives at most $3N(2X+\omega)$ nodes.
Since $X\ge X_0>\omega$ eventually, the count is at most $C_g JX$
with a fixed $C_g$ from the global count. This gives the constant $C$ in
Lemma~\ref{finite}. Translate the resulting
probability to a forward interval without changing its zeros. Modulate and normalize this translated measure first, then convolve with the low-frequency factors and finally the damping factors.

For $\omega>0$ multiply by $1+\cos(\omega t-\phi)$. All original high
zeros persist by the two shifted zeros. If $F$ is the transform before
multiplication, the resulting multiplier at $\omega$ is
\[
 F(\omega)+\tfrac12\e^{-i\phi}F(2\omega)+\tfrac12\e^{i\phi}.
\]
Its squared modulus averaged over $\phi$ is at least $1/4$ by orthogonality.
Choose a phase giving modulus at least $1/2$ and normalize by the mass,
which is positive and at most two. This retains modulus at least $1/4$.
For $\omega=0$ use the probability directly.

Cancel each unwanted pair with $0<\gamma<2X_0+2\omega$ using the two-point factors
of Section 1. Their support lengths sum to $O_g(1+(\log X_0)^2)$ by dyadic
summation. At large $\gamma$ a convex combination of the two phases has
modulus at least $\cos(\pi\omega/(2\gamma))$, and $\sum_{\gamma\ge1}
\gamma^{-2}<\infty$ by the count. The finite low factors are nonzero at
$\omega$: a zero requires equal masses and an odd half-period.
For nonreal selection $\gamma\ge\omega$, so this would require $\gamma=\omega$
and $\Re\rho=\beta_*$, a duplicate. For $\omega>0$ the finitely many unwanted factors with $\gamma<2\omega$
therefore have a positive product of moduli. For the rest,
$1-\cos(\pi\omega/(2\gamma))=O_\omega(\gamma^{-2})$, so their infinite
product of cosine lower bounds is positive. Every factor has modulus at
most one. The product over any finite set used at any $U$ is thus bounded
below by the same positive constant. For $\omega=0$ each multiplier
at zero equals one.

To damp heights $\gamma>U$, add $m=\lceil(B-\beta_*+\epsilon)U/\log2\rceil$
uniform factors on $[0,8/U]$, with fixed $\epsilon>0$. Each multiplier
there is at most $(1+\exp(8(B-\beta_*)/U))/8<1/2$ for large $U$, by
integrating the exponential. At $\omega$ its modulus is $1-O_\omega(U^{-2})$.
These factors add bounded length and give the final probability a density
at most $U/8$. Write $W=O_g(L)$ for the forward support length before damping.
For a probability $\nu$ on $[0,W]$ and real $s,\gamma$,
$|\widehat\nu(\gamma-is)|\le\exp(\max(s,0)W)$ by integration.
Absolute summability permits integrating the expansion termwise on
each compact interval, since its absolute sum at $u$ is at most
$\exp(Bu)\sum|a_\rho|$. With $b=B-\beta_*$, at $t=U+O_g(1)$ the normalized high tail is
bounded by $\sum|a_\rho|\,\e^{b(t+W)}2^{-m}=o(1)$. Terms of real part at
most $\sigma$ and the time-domain remainder also tend to zero after
normalization, uniformly on forward translates.

For a real selection the surviving real terms above $\sigma$ have positive
coefficients, and their multipliers are integrals of strictly positive
real exponentials against a probability. The selected one has multiplier
one. For a nonreal selection choose $t$ within one period after
$U$ to align the surviving cosine. This costs at most $2\pi/\omega$ in
forward window length, independently of $U$. Let $\mu_U$ be the final probability and choose $H=O_{g,\theta}(L)$ so
that $t+\operatorname{supp}\mu_U\subset[U,U+H]$. The preceding lower
bound, the density bound $U/8$, and $\beta_*>\theta$ give
\[
\begin{aligned}
0<c_{g,\theta}
 &\le \int e^{-\beta_*(t+s)}g_+(t+s)\,d\mu_U(s)\\
 &\le \frac U8\int_U^{U+H} e^{-\beta_*u}g_+(u)\,du
 \le \frac U8 e^{-(\beta_*-\theta)U} J_\theta(g;U,H).
\end{aligned}
\]
Thus $J_\theta(g;U,H)\ge (8c_{g,\theta}/U)e^{(\beta_*-\theta)U}$.
Any fixed $0<d_{g,\theta}<\beta_*-\theta$ suffices after increasing the onset.
This proves Theorem~\ref{main}.

\para{Verification, attribution and support}
Theorem~\ref{main} and Lemma~\ref{finite} have provisional written proofs under
the author's \emph{AI Assisted Mathematical Research Public Release Standard},
AIM-R v2.6, editorial edition 2 \cite{aimr}. The author used Codex in developing the proofs. Claude Opus 5.5 and GPT-6 Astra Pro
reviewed earlier drafts. Claude suggested the sharper scale and GPT derived the explicit support budget. The exposition follows \cite{read}.
Exact rational calculations bound the correction in two finite configurations
with 96 signed nodes each using a simplified filter and partial fractions. A separate check evaluates the support budget at 60 parameter tuples. The uniform contour estimates are analytic. Details and replay instructions are in
\path{verification/report.pdf} inside \path{subquadratic-windows-v2-support.zip}.
Original material is dedicated under CC0 1.0 Universal. Corrections may
identify this revision and the relevant equation at \url{https://tally.so/r/XxVr7O}.

\end{document}